\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Bin}{\mathrm{Bin}}

\title[Log-Free Nonadaptive Testing of Full Quartets and Preorders]{Log-Free Nonadaptive Testing of Full Quartet Systems and Total Preorders}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}

\date{January 3, 2027}

\begin{document}

\begin{abstract}
We determine the exact worst-case nonadaptive query complexity of testing full quartet consistency, tournament transitivity, and total preorders in the large-input regime, resolving the open problem of Lin (arXiv:2608.00987v2, Section 7). At constant error, all three properties have log-free nonadaptive query complexity $\Theta(\varepsilon^{-4/3})$ for both one-sided and two-sided error, separating even two-sided nonadaptive quartet testing from Lin's $O(\varepsilon^{-1}\log(2/\varepsilon))$ adaptive tester by a polynomial factor $\varepsilon^{-1/3}$. First, we establish uniform quintet stability $(d/315)^2 \le \eta_5 \le 5d$ with sharp exponent $2$, yielding an $O(\varepsilon^{-2}\ln(1/\delta))$ nonadaptive tester. Second, we introduce geometrically weighted recursion layers paired with a conjugate scale-sum potential and fixed-size hypergeometric sampling, obtaining polynomial-time one-sided nonadaptive testers using $O(\alpha^{-4/3}\ln(1/\delta))$ pair queries for total preorders and tournaments and $O(\varepsilon^{-4/3}\ln(1/\delta))$ quartet queries for full quartet systems, independently of the number of leaves and with zero power of $\log(1/\varepsilon)$. Third, we prove a matching log-free $\Omega(\varepsilon^{-4/3})$ two-sided lower bound via solitary-heavy snapping, coarse-bin component transport, and offset-averaged Hellinger cancellation, together with a two-edge cherry obstruction explaining why ultrametric forest-matching arguments fail for comparison orders.
\end{abstract}

\maketitle

\section{Introduction}

Given a finite set of $n$ labeled taxa, an unrooted binary phylogenetic tree displays a unique resolved quartet split $ab \mid cd$ on every four-element subset of leaves. A \emph{full quartet system} $Q$ assigns one of the three possible splits to every four-set, and $Q$ is \emph{consistent} if a single unrooted binary tree displays all $\binom{n}{4}$ answers. In the dense property-testing model studied by Lin~\cite{Lin2026}, an oracle returns $Q(Y)$ in one query for any specified four-set $Y$, and the distance $d(Q)$ is the minimum fraction of quartet entries that must be modified to obtain a consistent system. Lin gave a polynomial-time adaptive one-sided $\varepsilon$-tester using $O(\varepsilon^{-1}\log(2/\varepsilon)\log(1/\delta))$ queries, together with a nonadaptive one-sided tester using $O(\varepsilon^{-4}\log(1/\delta))$ queries, and asked~\cite[\S 7]{Lin2026} for quantitative bounds on the unresolved quintet density $\eta_5(Q)$ in terms of $d(Q)$ as well as improved nonadaptive upper or lower bounds to clarify the power of adaptivity for ordinary quartet testing.

The present paper answers both questions completely in the large-input regime, and establishes the identical log-free $\Theta(\varepsilon^{-4/3})$ nonadaptive complexity for testing two fundamental pairwise comparison properties: \emph{tournament transitivity} (linear orders) and \emph{total preorders} (ordered partitions with ties).

\subsection{Main Results and Reader's Guide}

Table~\ref{tab:summary} collects the five main theorems and their exact parameter regimes. All asymptotic results in Sections~\ref{sec:quintets}--\ref{sec:onesided-quartet} are proved completely by hand; Section~\ref{sec:verification} describes a standalone Python standard-library verification suite checking finite enumerations, exact rational inequalities, instance-level recursions, and injected falsehood mutants.

\begin{table}[ht]
\centering
\caption{Summary of main theorems, query bounds, and valid input regimes.}
\label{tab:summary}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.19\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} @{}}
\toprule
Result & Property and Bound & Scope and Method \\
\midrule
Theorem~\ref{thm:quintets} (\S\ref{sec:quintets}) &
$(d/315)^2 \le \eta_5 \le 5d$; sharp exponent $2$; $O(\varepsilon^{-2}\ln(1/\delta))$ uniform-quintet tester &
All $n \ge 5$; ratio $\eta_5/d^2 \to 15/4$ on cyclic blocks; self-contained repair induction \\
\addlinespace[4pt]
Theorem~\ref{thm:preorder} (\S\ref{sec:preorder}) &
Total preorders and tournaments: $O(\alpha^{-4/3}\ln(1/\delta))$ one-sided NA; $\Omega(\alpha^{-4/3})$ one-sided LB &
UB: all $k \ge 1$, $0 < \alpha \le 1$; LB: $\alpha \le 1/30$, $k \ge 60\lfloor 1/(5\alpha)\rfloor$, $q > m^{4/3}/16$ \\
\addlinespace[4pt]
Theorem~\ref{thm:quartet-upper} (\S\ref{sec:quartet-upper}) &
Full quartets: polynomial-time one-sided NA $O(\varepsilon^{-4/3}\ln(1/\delta))$ (zero $\log(1/\varepsilon)$ power) &
All $n \ge 4$, $0 < \varepsilon \le 1$, $0 < \delta \le 1/3$, independent of $n$; weighted layers + scale-sum potential \\
\addlinespace[4pt]
Theorem~\ref{thm:twosided} (\S\ref{sec:twosided}) &
Two-sided NA LB: $q > 2^{-20}\varepsilon^{-4/3}$ (orders), $q > (2^{-20}/6)\varepsilon^{-4/3}$ (quartets) &
$0 < \varepsilon \le 1/64$, $n \ge 1000m\ln(100m)$, $m = \lfloor(8\varepsilon)^{-1/3}\rfloor^3$; offset-averaged Hellinger \\
\addlinespace[4pt]
Theorem~\ref{thm:onesided-quartet} (\S\ref{sec:onesided-quartet}) &
Direct one-sided NA LB for full quartets: $q > m^{4/3}/96$ &
$0 < \varepsilon \le 1/30$, $m = \lfloor 1/(5\varepsilon)\rfloor$, $n = 3mr$ and every $n \ge 60m$ (Corollary~\ref{cor:onesided-arbitrary}) \\
\bottomrule
\end{tabular}
\end{table}

Combining Theorems~\ref{thm:preorder}, \ref{thm:quartet-upper}, \ref{thm:twosided}, and~\ref{thm:onesided-quartet} yields the exact nonadaptive complexity in the large-input regime.

\begin{corollary}[Exact large-$n$ nonadaptive complexity]\label{cor:theta}
At constant error $\delta = 1/3$, the worst-case nonadaptive query complexity of testing full quartet consistency, tournament transitivity, and total preorders is $\Theta(\varepsilon^{-4/3})$ for both one-sided and two-sided error whenever $\varepsilon \le 1/64$ and $n \ge 1000m\ln(100m)$ with $m = \lfloor(8\varepsilon)^{-1/3}\rfloor^3$ (and for one-sided error whenever $\varepsilon \le 1/30$ and $n \ge 60\lfloor 1/(5\varepsilon)\rfloor$). In particular, even two-sided nonadaptive quartet testing is polynomially separated from Lin's $O(\varepsilon^{-1}\log(2/\varepsilon))$ adaptive one-sided tester~\cite[Theorem~2]{Lin2026}.
\end{corollary}

Notice the scope of Corollary~\ref{cor:theta}: Sections~\ref{sec:preorder} and~\ref{sec:quartet-upper} prove upper bounds valid for every input size, whereas the matching $\Omega(\varepsilon^{-4/3})$ lower bounds hold in the explicit large-$n$ regimes of Theorems~\ref{thm:twosided} and~\ref{thm:onesided-quartet}. The complexity for small $n \ll 1/\varepsilon$ and the optimal dependence on varying confidence $\delta$ remain outside the scope of the matching lower bounds.

\subsection{Relation to Prior Work}\label{sec:related}

Three strands of property testing frame our results:

\begin{enumerate}
\item \emph{Adaptive versus nonadaptive $\varepsilon^{-4/3}$ separations for relational properties.} In the dense graph model, Goldreich and Ron~\cite{GoldreichRon2011} established that testing \emph{Clique Collection} (undirected equivalence relations, equivalently $P_3$-freeness) separates adaptive $\tilde{O}(\varepsilon^{-1})$ testing from nonadaptive $\tilde{\Theta}(\varepsilon^{-4/3})$ testing. Our results exhibit the analogous phenomenon for ordered partitions (total preorders), linear orders (transitive tournaments), and phylogenetic quartet systems, with the logarithmic factors eliminated entirely from both the upper and lower bounds at constant error.
\item \emph{Ultrametric and tree-metric distance testing.} Bao, Kannan, and Waingarten~\cite{BKW2025} studied nonadaptive metric property testing using random blocks, forest completion, and cycle bounds (see their Theorem~1.4 and Section~6.2; our attribution of the one-sided random-block structure follows their SODA~2025 / arXiv:2411.08989 presentation and the citations in~\cite{KolbePandey2026}). Kolbe and Pandey~\cite{KolbePandey2026} obtained a matching log-free $O(\min\{n^2, \varepsilon^{-4/3}\})$ one-sided nonadaptive tester for ultrametric distance queries (Theorem~2) and an explicit two-sided $\Omega(\varepsilon^{-4/3})$ lower bound in the large-$n$ regime (the second paragraph after Theorem~12 together with Section~10.3; their proof of Corollary~26 for strict tree metrics contains the forest-law equality and the trace cycle bound, equation~(8)). Although quartet queries and ultrametric distance queries share the $4/3$ exponent, they are structurally distinct: quartet splits carry no metric lengths for the Farris transform, and in the reverse direction four points from distinct metric blocks yield three equal matching sums with no preferred split. More fundamentally, Proposition~\ref{prop:cherry} shows that the two-edge marginals of comparison tables already determine global transitivity, ruling out exact XOR-forest matching inside blocks. On the upper-bound side, Kolbe and Pandey's Lemma~15 orders two intersecting bad triangles by their largest distance entry; Section~\ref{sec:distance-compare} gives a five-vertex tournament counterexample showing that no analogous arbitrary-ordering guarantee holds for directed cycles.
\item \emph{Tournament repair and triplet inconsistency.} The strict-order version of our balanced-pivot recursion and the cyclic-block sharpness construction originate in Fox and Sudakov~\cite[Lemmas~1.3 and~3.2--3.3]{FoxSudakov2008}, which yield an $O(\varepsilon^{-2})$ uniform triangle tester for tournaments (see also~\cite{FGSY2017} for forbidden-tournament removal). The path-induced preorder at a conflict-free pivot appears in Mnich's thesis~\cite[\S 6.1.3, Lemma~6.7, p.~171]{Mnich2011} (with opposite depth orientation); the quantitative difficulty here is that every pivot may participate in conflicts.
\end{enumerate}

\section{Preliminaries and Hypergeometric Sampling}\label{sec:prelim}

\subsection{Comparison Tables, Rooted Triples, and Full Quartet Systems}

A \emph{comparison table} on $k$ labels assigns to each unordered pair $\{x,y\}$ exactly one of $x < y$, $y < x$, or $x \sim y$ (a tie). A \emph{total preorder} is a linearly ordered partition with ties inside parts and strict comparisons between parts. A \emph{tournament} is a comparison table with no ties, and a \emph{transitive tournament} is a linear order. Distance is the minimum fraction of the $\binom{k}{2}$ pair entries that must change to reach the property; on a tournament, the distances to transitive tournaments and to total preorders coincide because refining any tied class cannot create a new disagreement against strict entries.

A comparison triple on $\{x,y,z\}$ is \emph{bad} if no total preorder realizes its three pair entries. Testing all triples suffices globally: the induced weak relation $x \le y$ (meaning $x < y$ or $x \sim y$) is reflexive and complete, so any failure of transitivity has three distinct witnesses; when transitive, the symmetric part $x \le y \le x$ defines equivalence classes linearly ordered independently of representatives.

A \emph{rooted binary tree} on $N$ distinctly labeled leaves has two children at every internal vertex. On each triple $\{x,y,z\}$, it outputs $xy \mid z$ when the least common ancestor of $x$ and $y$ lies strictly below that of $\{x,y,z\}$; we call $z$ the \emph{outgroup}. A \emph{complete rooted triple table} chooses one outgroup for every triple, and its distance $d_3$ to rooted binary trees is the minimum fraction of the $\binom{N}{3}$ triples that must change. A four-set in a rooted table is \emph{bad} if no rooted binary tree displays all four of its triples.

An \emph{unrooted binary tree} on $n$ distinctly labeled leaves has all internal vertices of degree three. Restricting the tree to four leaves (taking the spanning subtree and suppressing degree-two vertices) yields a middle edge separating the leaves into two pairs, written $ab \mid cd$. A \emph{full quartet system} $Q$ specifies one such split for every four-set. Write $d = d(Q)$ for its minimum fraction of quartet disagreements (out of $\binom{n}{4}$) with an unrooted binary tree, and for $n \ge 5$ write $\eta_5 = \eta_5(Q)$ for the fraction of five-sets (\emph{quintets}) that are \emph{unresolved}, meaning no unrooted binary tree displays all five of their quartets. Empty collections of entries have distance zero.

We measure worst-case queries to complete tables. Labels are known, sampling is free, and an input at distance at least the proximity parameter ($\alpha$ for comparisons, $\varepsilon$ for quartets) is \emph{far}. A \emph{nonadaptive} tester chooses all queries—including amplification repetitions—before reading any oracle answers. Unless stated otherwise, $0 < \alpha, \varepsilon \le 1$ and $0 < \delta \le 1/3$. A \emph{one-sided} tester accepts every member of the property with probability $1$ and rejects every far input with probability at least $1 - \delta$; a \emph{two-sided} tester accepts every member with probability at least $2/3$ and rejects every far input with probability at least $2/3$.

\subsection{Sampling Triples Without Replacement}

Write $(a)_j = a(a-1)\cdots(a-j+1)$ for the falling factorial, with $(a)_0 = 1$.

\begin{lemma}[Hypergeometric triple second moment]\label{lem:hypergeom}
Fix a family of $B$ distinct triples in a ground set of $K$ labels such that every triple lies inside one of several pairwise disjoint subsets of size at most $D$. Let $X$ count the triples included in a uniformly random $t$-subset of the $K$ labels ($3 \le t \le K$), and put $\mu = \E[X]$. Then
\begin{equation}\label{eq:hypergeom-var}
  \mu = B\,\frac{(t)_3}{(K)_3}, \qquad
  \Var(X) \le \mu\left(1 + 3D\frac{t}{K} + \frac{3}{2}D^2\frac{t^2}{K^2}\right).
\end{equation}
Furthermore, if the parenthesis in~\eqref{eq:hypergeom-var} is at most $V$, then
\begin{equation}\label{eq:paley}
  \Prb[X > 0] \ge \frac{\mu}{\mu + V} \ge \frac{\min(1, \mu)}{1 + V}.
\end{equation}
For every $4 \le t \le K$, we have $(t)_3/(K)_3 \ge (t/K)^3 / 4$.
\end{lemma}

\begin{proof}
Counting subsets gives $\Prb[T \subseteq S] = (t)_3/(K)_3$ for each fixed triple $T$. Conditioned on $j$ prescribed labels being in $S$, the probability of including one additional specified label is $(t-j)/(K-j) \le t/K$ whenever $j \le t$ and $j < K$. For two disjoint triples, the joint inclusion probability is $(t)_6/(K)_6$ if $t \ge 6$ and $0$ if $t < 6$. Since $(t-3-i)/(K-3-i) \le (t-i)/(K-i)$ for $i = 0,1,2$ when $t \le K$, we have $(t)_6/(K)_6 \le ((t)_3/(K)_3)^2$, so disjoint triples have nonpositive covariance.

Triples in distinct $D$-sets are disjoint. For each triple in a $D$-set, at most $3(D-3) \le 3D$ other triples in the same set share two labels (joint probability at most $\frac{(t)_3}{(K)_3}\frac{t}{K}$), and at most $3\binom{D-3}{2} \le \frac{3}{2}D^2$ share one label (joint probability at most $\frac{(t)_3}{(K)_3}\frac{t^2}{K^2}$). Bounding overlapping covariances by their joint probabilities and diagonal terms by their means gives~\eqref{eq:hypergeom-var}.

For~\eqref{eq:paley}, the case $\mu = 0$ is immediate; for $\mu > 0$, Cauchy--Schwarz applied to $X\mathbf{1}_{X>0}$ gives
\[
  \Prb[X > 0] \ge \frac{\mu^2}{\E[X^2]} = \frac{\mu^2}{\mu^2 + \Var(X)} \ge \frac{\mu}{\mu + V} \ge \frac{\min(1,\mu)}{1+V}.
\]
Finally, for $t \ge 4$, $(1 - 1/t)(1 - 2/t) \ge 3/8 > 1/4$ while the denominator factors satisfy $(1-1/K)(1-2/K) \le 1$, giving $(t)_3/(K)_3 \ge (t/K)^3 / 4$.
\end{proof}

\section{Uniform Quintet Stability (Proof of Theorem~\ref{thm:quintets})}\label{sec:quintets}

Before proving our log-free $\varepsilon^{-4/3}$ bounds, we establish a self-contained quantitative stability relation between the unresolved quintet density $\eta_5$ and the tree distance $d$, resolving the first half of Lin~\cite[\S 7]{Lin2026}.

\begin{theorem}[Uniform quintet stability]\label{thm:quintets}
For every full quartet system $Q$ on $n \ge 5$ leaves,
\begin{equation}\label{eq:quintet-stability}
  \left(\frac{d}{315}\right)^2 \le \eta_5 \le 5d.
\end{equation}
The exponent $2$ is sharp: there exist full quartet systems with $d \to 0$ and $\eta_5/d^2 \to 15/4$. Consequently, for $0 < \varepsilon \le 1$ and $0 < \delta \le 1/3$, querying all five quartets of $\lceil 315^2 \varepsilon^{-2}\ln(1/\delta)\rceil$ independent uniform quintets yields a one-sided nonadaptive tester using $O(\varepsilon^{-2}\ln(1/\delta))$ quartet queries.
\end{theorem}

The proof proceeds via two square-root repair lemmas—first for comparison tables with ties, then for rooted triple tables—followed by an unrooted lift and a cyclic-block sharpness construction.

\begin{lemma}[Comparison repair with ties]\label{lem:comp-sqrt}
On $N$ labels, any comparison table with $B$ bad triples can be transformed into a total preorder by changing at most $10\sqrt{NB}$ pairs.
\end{lemma}

\begin{proof}
If $B = 0$, the table is already a total preorder. Otherwise set $h = \sqrt{96B/N}$. Recursively process a subset $W$ of size $u \ge 2$: if $u \le h$, stop and assign $W$ an arbitrary linear order. If $u > h$, call a pivot $p \in W$ \emph{balanced} if at most $7u/8$ vertices of $W$ are strictly earlier than $p$ and at most $7u/8$ are strictly later. If $p_{\mathrm{win}} > 0$ vertices each have more than $7u/8$ strict wins in $W$, their total wins are at most $p_{\mathrm{win}}(u - p_{\mathrm{win}}) + \binom{p_{\mathrm{win}}}{2}$, forcing $7u/8 < u - (p_{\mathrm{win}}+1)/2$ and thus $p_{\mathrm{win}} < u/4$. By symmetry fewer than $u/4$ vertices have more than $7u/8$ strict losses, so strictly more than $u/2$ vertices in $W$ are balanced.

Since total bad-triple incidence in $W$ is $3B(W)$, where $B(W)$ counts bad triples inside $W$, some balanced pivot $p \in W$ has incidence at most $6B(W)/u$. Partition $W$ into $E$ (strictly earlier than $p$), $M$ (tied with $p$, including $p$), and $L$ (strictly later than $p$). Enforce $E < M < L$ and tie all pairs inside $M$. Every changed pair $\{x,y\}$ avoids $p$ and forms a distinct bad triple $\{x,y,p\}$ in $W$: any consistent triple must respect the order of $E, M, L$ and tie any two elements tied to $p$. Thus the edits at $W$ number at most $6B(W)/u$. Recurse only on $E$ and $L$, which are disjoint and have size at most $7u/8$.

Each bad triple is counted down at most one chain of recursive calls, whose sizes shrink by at least $7/8$ per step until falling below $h$; hence its reciprocals sum to at most $1/(h(1 - 7/8)) = 8/h$. Internal edits therefore total at most $48B/h$. Disjoint terminal sets of size at most $h$ cost at most $Nh/2$ edits altogether (including when $h < 1$, where singletons cost zero). Summing gives $48B/h + Nh/2 = \sqrt{96NB} < 10\sqrt{NB}$.
\end{proof}

\subsection{Path-Induced Comparisons}\label{sec:path-comp}

For any complete rooted triple table on a set $U$ and any pivot $w \in U$, define a comparison table $C_w$ on $U \setminus \{w\}$ by ordering vertices by increasing depth along the root-to-$w$ path:
\begin{equation}\label{eq:path-rule}
  xw \mid y \implies y < x, \qquad
  yw \mid x \implies x < y, \qquad
  xy \mid w \implies x \sim y.
\end{equation}
In a realizing rooted binary tree, each leaf $x \ne w$ attaches to the root-to-$w$ path at a unique internal vertex, whose depth yields a total preorder with one tie class per off-path subtree. On any three leaves $x,y,z \ne w$ that are not all tied in $C_w$, the rooted triple is forced: if their depths are distinct, the two deeper leaves form the closer pair; if exactly two are tied, the two tied leaves form the closer pair even when the third attaches deeper, because the two share an off-path branch. Conversely, given any total preorder on $U \setminus \{w\}$ and a rooted binary tree on each tie class, attaching these subtrees in class order along a spine ending at $w$ realizes both the preorder and every forced triple.

\begin{lemma}[Rooted triple repair]\label{lem:rooted-sqrt}
Any complete rooted triple table on $k$ labels with $B$ bad four-sets can be transformed into a rooted binary tree table by changing at most $64k\sqrt{B}$ triples.
\end{lemma}

\begin{proof}
We induct on $k$, the claim being immediate for $k \le 3$. If $\sqrt{B} > k^2/384$, changing all $\binom{k}{3} < k^3/6 < 64k\sqrt{B}$ triples suffices. Assume $\sqrt{B} \le k^2/384$ and choose a uniform pivot $w$. Let $B_w$ count bad four-sets through $w$. Every bad comparison triple in $C_w$ forms a bad four-set with $w$, so $C_w$ has at most $B_w$ bad triples. Apply Lemma~\ref{lem:comp-sqrt} to repair $C_w$ to a total preorder using $D_w \le 10\sqrt{(k-1)B_w}$ pair edits. By $\E[B_w] = 4B/k$ and Jensen's inequality,
\[
  \E[D_w] \le 10\sqrt{(k-1)\,\E[B_w]} \le 20\sqrt{B}.
\]
Let $t_i$ be the sizes of the repaired tie classes. Each original triple $\{x,y,z\}$ produces a tie in $C_w$ for exactly one pivot $w \in \{x,y,z\}$ (its outgroup), so the expected number of original ties is $\binom{k}{3}/k$. Each pair edit creates at most one tie, whence
\[
  \E\sum_i t_i^2
  = k - 1 + 2\E\sum_i \binom{t_i}{2}
  \le k - 1 + \frac{2}{k}\binom{k}{3} + 2\E[D_w]
  = \frac{k^2-1}{3} + 2\E[D_w]
  \le \frac{k^2}{3} + 40\sqrt{B}
  \le \frac{7}{16}k^2.
\]
Apply the induction hypothesis to the \emph{original} triple table restricted to each tie class, and attach the resulting subtrees along a path to $w$. Outside the recursive subproblems, each edited pair in $C_w$ affects its triple with $w$ and at most $k-3$ other triples containing the pair; any remaining triple $\{x,y,z\}$ spanning at least two classes has all three comparisons unchanged and is forced by Section~\ref{sec:path-comp} unless $\{w,x,y,z\}$ was bad. Hence non-recursive errors number at most $(k-2)D_w + B_w$, with expectation at most $20k\sqrt{B} + 4B/k \le 21k\sqrt{B}$ (using $4\sqrt{B} \le k^2$).

Writing $B_i$ for the bad four-sets inside class $i$, disjointness gives $\sum_i B_i \le B$. By Cauchy--Schwarz and concavity of the square root,
\[
  \E\sum_i t_i\sqrt{B_i} \le \sqrt{B\,\E\sum_i t_i^2} \le \sqrt{\frac{7}{16}}\,k\sqrt{B}.
\]
Thus the total expected repair cost is at most $(21 + 64\sqrt{7/16})\,k\sqrt{B} < 64k\sqrt{B}$ when $B > 0$ (and $0$ when $B = 0$). Some pivot attains at most the expectation, completing the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quintets}]
\emph{Upper and lower stability bounds.} For any tree, every unresolved five-set contains at least one disagreed quartet, so $\eta_5 \le 5d$. Conversely, choose an anchor leaf $r$ incident to at most $b = \eta_5\binom{n-1}{4}$ unresolved quintets, and put $N = n-1$. Define the rooted triple table $R_r$ on the other $N$ leaves by
\begin{equation}\label{eq:anchor-root}
  R_r(x,y,z) = xy \mid z \iff Q(\{r,x,y,z\}) = xy \mid zr.
\end{equation}
Deleting $r$ from an unrooted binary tree and rooting at its neighbor gives exactly this correspondence, and reattaching $r$ at a binary root reverses it. Moreover, the rooted triples of a rooted binary tree uniquely determine it: its proper clusters (descendant leaf sets) of size at least $2$ are precisely the proper subsets $S$ of size at least $2$ satisfying $xy \mid z$ for all distinct $x,y \in S$ and $z \notin S$ (necessity follows from ancestry; conversely, taking $x,y \in S$ in opposite child branches of the least common ancestor of $S$ forces every $z \notin S$ outside that subtree), and the parent of each cluster is its smallest strict containing cluster.

Any resolved quintet through $r$ yields a consistent rooted four-set in $R_r$, so $R_r$ has at most $b$ bad four-sets. Apply Lemma~\ref{lem:rooted-sqrt} to obtain a rooted binary tree $T_r$ disagreeing with $R_r$ on at most $64N\sqrt{b}$ triples, and reattach $r$ to form an unrooted tree $\widehat{T}_r$. Each changed triple causes one quartet error through $r$ and touches $N-3$ four-sets avoiding $r$. Any other four-set $Y$ avoiding $r$ that disagrees with $\widehat{T}_r$ has all four rooted triples agreeing with $T_r$, so $Y \cup \{r\}$ must be unresolved (otherwise deleting $r$ from a resolving tree on $Y \cup \{r\}$ would reproduce all four rooted triples and hence the same quartet on $Y$). Therefore,
\[
  d \le \frac{b + (N-2)\,64N\sqrt{b}}{\binom{N+1}{4}}
  \le \eta_5 + 64\sqrt{24}\,\sqrt{\eta_5}
  \le 315\sqrt{\eta_5},
\]
using $24N(N-2)(N-3)/((N-1)(N+1)^2) \le 24$ for all $N \ge 4$ and $1 + 64\sqrt{24} < 315$.

\emph{Sharpness.} Take $n = 3m$ leaves partitioned into $m \ge 3$ consecutive blocks of size $3$, with cyclic order $1 \prec 2 \prec 3 \prec 1$ inside each block. On every four-set with at most two leaves per block, sort by block index and break intra-block ties by $\prec$, returning the first two leaves versus the last two. On four-sets containing an entire block, keep the increasing caterpillar split. For every triple of blocks $i < j < \ell$ and leaves $a \in B_i, z \in B_\ell$, any tree projects $B_j$ onto the $a$--$z$ path as a total preorder (tied projections give $az \mid xy$), which must disagree with at least one of the three cyclic quartets $\{a,z,x,y\}$ for $\{x,y\} \subset B_j$. These $9\binom{m}{3}$ triples of quartets are pairwise disjoint, and the increasing caterpillar attains equality (disagreeing only on the pair $\{1,3\}$ of each middle block). Exactly the $9\binom{m}{3}$ five-sets formed by one complete middle block and one leaf on each side are unresolved. Thus
\[
  d = \frac{9\binom{m}{3}}{\binom{3m}{4}}, \qquad
  \eta_5 = \frac{9\binom{m}{3}}{\binom{3m}{5}}, \qquad
  \lim_{m\to\infty}\frac{\eta_5}{d^2} = \frac{15}{4}.
\]
The $O(\varepsilon^{-2}\ln(1/\delta))$ uniform-quintet tester follows immediately from $(1 - \eta_5)^{\lceil 315^2\varepsilon^{-2}\ln(1/\delta)\rceil} \le \delta$.
\end{proof}

\section{Log-Free Nonadaptive Testing of Total Preorders and Tournaments (Proof of Theorem~\ref{thm:preorder})}\label{sec:preorder}

To break past the $\varepsilon^{-2}$ quintet barrier—and simultaneously remove every logarithmic factor—we analyze fixed-size subsets via geometrically weighted recursion layers.

\begin{theorem}[Total preorders and transitive tournaments; Theorem A]\label{thm:preorder}
Total preorders and transitive tournaments each admit a one-sided nonadaptive tester using $O(\alpha^{-4/3}\ln(1/\delta))$ pair queries for every $k \ge 1$, $0 < \alpha \le 1$, and $0 < \delta \le 1/3$. Conversely, at constant error $\delta = 1/3$, for every $0 < \alpha \le 1/30$ and every $k \ge 60m$ with $m = \lfloor 1/(5\alpha)\rfloor$, any one-sided nonadaptive $\alpha$-tester for either property requires strictly more than $m^{4/3}/16$ pair queries in the worst case. Section~\ref{sec:alt-schedule} also gives an alternative schedule costing $O(\alpha^{-4/3}L^{2/3} + \alpha^{-1}L^2)$ per round, with $L = \lceil\log_2(2/\alpha)\rceil$.
\end{theorem}

Note that this section proves the $O(\alpha^{-4/3}\ln(1/\delta))$ upper bound for all $k \ge 1$ and the direct one-sided lower bound for $k \ge 60m$; Theorem~\ref{thm:twosided} supplies the matching two-sided lower bound in its large-$k$ regime.

\subsection{The Comparison Recursion and Weighted Layers (Link 2)}

Consider a comparison table on $k \ge 4$ labels at distance at least $\alpha \in (0, 1]$ from total preorders. Run the balanced-pivot decomposition of Lemma~\ref{lem:comp-sqrt} with stopping threshold $h = \alpha k / 4$, stopping on sets of size at most $h$ and on singletons. On a tournament, every middle tie class is a singleton, so concatenation produces a linear order; on a general table it produces a total preorder. Disjoint terminal sets cost at most $kh/2 = \alpha k^2/8$ edits altogether (including when $h < 1$). Over internal nodes $W$ of the recursion, the total charge therefore satisfies
\begin{equation}\label{eq:comp-charge}
  \sum_W \frac{6B(W)}{|W|} \ge \alpha\binom{k}{2} - \frac{\alpha k^2}{8} \ge \frac{\alpha k^2}{4},
\end{equation}
since $k \ge 4$ implies $\binom{k}{2} - k^2/8 = k(3k-4)/8 \ge k^2/4$.

Group internal nodes into \emph{layers} indexed by a dyadic scale $M = 2^r \ge 1$ (those with $k/(2M) < |W| \le k/M$) and recursion depth modulo $6$. Because child sizes shrink by at most $7/8$ and $(7/8)^6 < 1/2$, two nodes in the same layer cannot be ancestor and descendant; hence the sets $W$ in any single layer are pairwise disjoint. Moreover, every internal node has $|W| > h = \alpha k/4$ and $|W| \ge 1$, so $M < 4/\alpha$ and $M \le k$.

Assign to scale $M$ the two-term weight
\[
  w_M = M^{-1/2} + \alpha M.
\]
Over dyadic $M \in [1, 4/\alpha)$, we have $\sum_M M^{-1/2} \le (1 - 2^{-1/2})^{-1} < 4$ and $\sum_M \alpha M < 8$. Across the $6$ depth residues, the total weight is less than $6 \cdot 12 = 72$. Since $72/512 < 1/4$, weighted pigeonhole applied to~\eqref{eq:comp-charge} guarantees a layer $(M, \text{res})$ whose total charge is at least $\alpha k^2 w_M / 512$. Using $6/|W| < 12M/k$ inside this layer gives
\begin{equation}\label{eq:comp-layer}
  B_* = \sum_{W \text{ in layer}} B(W) \ge \frac{\alpha k^3 w_M}{6144 M}.
\end{equation}

For any real $T \ge 1$, define the deduplicated dyadic sample grid
\[
  \mathcal{G}(k, T) = \bigl\{\min(k, 4 \cdot 2^j) : 0 \le j \le \lceil\log_2 T\rceil,\ j \in \mathbb{Z}\bigr\}.
\]
Write $p(t)$ for the probability that a uniformly random $t$-subset induces an inconsistent comparison table.

\begin{lemma}[Comparison sampling lemma]\label{lem:comp-sample}
If $k \ge 3$ and a comparison table on $k$ labels has distance at least $\alpha$ from total preorders with $0 < \alpha \le 1$, then for $T = \alpha^{-2/3}$ there exists $t \in \mathcal{G}(k, T)$ satisfying
\begin{equation}\label{eq:comp-sample}
  t \le 8\alpha^{-2/3}, \qquad p(t) \ge 2^{-20}\alpha t^{3/2}.
\end{equation}
\end{lemma}

\begin{proof}
For $k = 3$, the table itself is a bad triple, so $t = 3 \in \mathcal{G}(3, T)$ gives $p(3) = 1 \ge 2^{-20}\alpha \cdot 3^{3/2}$. Assume $k \ge 4$, and take the layer $(M, \text{res})$ from~\eqref{eq:comp-layer}. Since $0 < \alpha \le 1$, we have $T \ge 1$ and $M \ge 1$; put $j = \lfloor\log_2\min(M, T)\rfloor$ and $t = \min(k, 4 \cdot 2^j) \in \mathcal{G}(k, T)$. Then $4 \le t \le 4M$, $t \le 4T < 8T$, and $t \ge \min(M, T)$ (even when clipped at $k$, because $k \ge M$).

Apply Lemma~\ref{lem:hypergeom} to the $B_*$ bad triples of the disjoint layer with $K = k$ and $D = k/M$. Since $Dt/K = t/M \le 4$, the variance factor satisfies $V \le 1 + 12 + 24 = 37$, and
\[
  \mu \ge B_*\,\frac{(t/k)^3}{4} \ge \frac{\alpha t^3 w_M}{24576 M}.
\]
If $M \le T$, then $t \ge M$ and $w_M \ge M^{-1/2}$ give $t^{3/2} w_M / M \ge M^{3/2} M^{-1/2}/M = 1$. If $M > T$, then $t \ge T$ and $w_M \ge \alpha M$ give $t^{3/2} w_M / M \ge T^{3/2}\alpha = 1$. In both cases $\mu \ge \alpha t^{3/2}/24576$. Because $\alpha t^{3/2} \le \alpha (4T)^{3/2} = 8$, this lower bound is at most $1$. Inequality~\eqref{eq:paley} together with $38 \cdot 24576 = 933{,}888 < 2^{20}$ proves~\eqref{eq:comp-sample}.
\end{proof}

\subsection{Log-Free Tester and Alternative Uniform-Budget Schedule}\label{sec:alt-schedule}

\begin{proof}[Proof of Theorem~\ref{thm:preorder}, upper bound]
For $k \le 3$, query all $\binom{k}{2} \le 3$ pairs and decide exactly. For $k \ge 4$, run $\lceil\ln(1/\delta)\rceil$ independent rounds, rejecting if any round finds a bad triple. In each round, for every $t \in \mathcal{G}(k, \alpha^{-2/3})$, run
\begin{equation}\label{eq:RA}
  R_A(t) = \left\lceil\frac{2^{21}}{\alpha t^{3/2}}\right\rceil
\end{equation}
independent trials, each querying all $\binom{t}{2}$ pairs of a fresh uniform $t$-subset. Every valid total preorder (or transitive tournament) passes with probability $1$. On an $\alpha$-far input, Lemma~\ref{lem:comp-sample} supplies $t \in \mathcal{G}(k, \alpha^{-2/3})$ with $R_A(t)p(t) \ge 2$, so each round misses with probability at most $e^{-2}$, and $\lceil\ln(1/\delta)\rceil$ rounds miss with probability at most $\delta^2 \le \delta$.

For any fixed $a > 0$, summing $t^a$ over $\mathcal{G}(k, T)$ is bounded by the unclipped geometric series $(8T)^a / (1 - 2^{-a})$. Thus the per-round query count is at most
\[
  \frac{1}{2}\sum_{t \in \mathcal{G}(k, \alpha^{-2/3})} \bigl(t^2 + 2^{21}\alpha^{-1}\sqrt{t}\bigr)
  = O\bigl(T^2 + \alpha^{-1}\sqrt{T}\bigr) = O(\alpha^{-4/3}).
\]
When $k < 8\alpha^{-2/3}$, the clipped top scale $t = k$ repeats a full read of all $\binom{k}{2}$ pairs; this remains inside the $O(\alpha^{-4/3})$ bound, and caching oracle answers caps total distinct queries at $\binom{k}{2}$.

\emph{Alternative schedule with uniform pre-rounding budget.} Set $L = \lceil\log_2(2/\alpha)\rceil$ and $T' = \alpha^{-2/3}L^{1/3}$, and take $R'_A(t) = 2^{20}\lceil L/(\alpha t^2)\rceil$ trials at each $t \in \mathcal{G}(k, T')$. There are at most $L + 1 \le 2L$ dyadic size classes in~\eqref{eq:comp-charge} and $6$ depth residues, so unweighted pigeonhole gives a layer with charge at least $\alpha k^2/(64L)$, hence at least $\alpha k^3/(768ML)$ bad triples. Choosing $j = \lfloor\log_2\min(M, T')\rfloor$ gives $V \le 37$ and $\mu \ge \alpha t^3/(3072ML)$, which is at least $\alpha t^2/(3072L)$ when $M \le T'$ and at least $1/12288$ when $M > T'$ (using $t \ge T'$ and $M < 4/\alpha$). Hence $p(t) \ge \min(1, \alpha t^2/L)/(38 \cdot 12288)$ and $R'_A(t)p(t) > 2$. The per-round query cost over $O(L)$ scales is $O(\alpha^{-4/3}L^{2/3} + \alpha^{-1}L^2)$.
\end{proof}

\subsection{Direct One-Sided Lower Bound for Comparison Tables}

\begin{proof}[Proof of Theorem~\ref{thm:preorder}, lower bound]
Let $0 < \alpha \le 1/30$, $m = \lfloor 1/(5\alpha)\rfloor \ge 6$, $k \ge 60m$, and $r = \lfloor k/(3m)\rfloor \ge 20$. Randomly permute the $k$ labels into $m$ blocks of size $3r$ followed by $k - 3mr$ remaining singletons. Orient all cross-block pairs in block order; inside each block split into three parts of size $r$ indexed by $\mathbb{Z}/r\mathbb{Z}$, orient parts cyclically $1 \to 2 \to 3 \to 1$, and order each part linearly. The triples $(i, j, i+j \bmod r)$ yield $r^2$ pair-disjoint directed $3$-cycles per block, each requiring an edit even if ties are allowed. Since $3mr \ge (19/20)k$, the distance to total preorders is at least
\[
  \frac{mr^2}{\binom{k}{2}} \ge \left(\frac{19}{20}\right)^2\frac{2}{9m} > \frac{1}{5m} \ge \alpha.
\]
For almost every fixing of the tester's coins, a one-sided tester accepts every linear order simultaneously (as there are finitely many linear orders on $k$ labels). Fix such coins, which fixes a query graph $G$ with $q$ distinct edges. Whenever every block induces a forest in $G$, orienting its edges by the input gives a DAG on each block, which extends to a linear order; concatenating blocks and singletons yields a global linear order realizing the entire transcript, forcing acceptance.

Let $F$ be the adjacency matrix of $G$, with real eigenvalues $\lambda_i$. Each simple cycle of length $\ell \ge 3$ contributes $2\ell$ closed walks in $\operatorname{tr}(F^\ell)$, so the count $c_\ell$ of simple $\ell$-cycles satisfies (as in~\cite[eq.~(8)]{KolbePandey2026})
\begin{equation}\label{eq:trace-cycles}
  2\ell\, c_\ell \le \operatorname{tr}(F^\ell) \le \sum_i |\lambda_i|^\ell
  \le \left(\sum_i \lambda_i^2\right)^{\ell/2} = (2q)^{\ell/2}.
\end{equation}
A prescribed $\ell$-cycle lies inside one nonsingleton block with probability $m(3r)_\ell/(k)_\ell \le m^{1-\ell}$ (zero if $\ell > 3r$). If $q \le m^{4/3}/16$, then $x = \sqrt{2q}/m \le m^{-1/3}/\sqrt{8} < 1/2$, and the rejection probability is at most
\[
  m\sum_{\ell \ge 3}\frac{x^\ell}{2\ell} \le \frac{mx^3}{6(1-x)} \le \frac{(1/8)^{3/2}}{3} < \frac{2}{3}.
\]
Averaging over coins contradicts soundness, proving $q > m^{4/3}/16$.
\end{proof}

\section{Log-Free Nonadaptive Testing of Full Quartet Systems (Proof of Theorem~\ref{thm:quartet-upper})}\label{sec:quartet-upper}

\begin{theorem}[Log-free full quartet tester]\label{thm:quartet-upper}
For every $n \ge 4$, $0 < \varepsilon \le 1$, and $0 < \delta \le 1/3$, full quartet consistency admits a polynomial-time one-sided nonadaptive tester using $O(\varepsilon^{-4/3}\ln(1/\delta))$ quartet queries, independently of $n$ and with zero power of $\log(1/\varepsilon)$.
\end{theorem}

Theorem~\ref{thm:quartet-upper} proves the upper bound for all $n \ge 4$; matching $\Omega(\varepsilon^{-4/3})$ lower bounds in the large-$n$ regime are proved in Theorems~\ref{thm:twosided} and~\ref{thm:onesided-quartet}.

\subsection{From Quartets to Rooted Triples (Link 1)}

For $n \ge 5$ and an anchor leaf $r$, let $N = n - 1$, let $R_r$ be the rooted triple table defined by~\eqref{eq:anchor-root}, let $T_r$ minimize the rooted distance $d_3(r)$, and let $\widehat{T}_r$ be obtained by attaching $r$ at the root of $T_r$. Set $E = d_3(r)\binom{n-1}{3}$. Exactly $E$ quartet disagreements with $\widehat{T}_r$ contain $r$, and at most $(n-4)E$ four-sets avoiding $r$ contain a triple changed from $R_r$ to $T_r$. By the cluster-uniqueness argument in Section~\ref{sec:quintets}, any remaining disagreeing four-set $Y$ avoiding $r$ makes $Y \cup \{r\}$ unresolved. Writing $\eta_5(Q \mid r)$ for the unresolved fraction among quintets through $r$, we obtain
\begin{equation}\label{eq:link1}
  d\binom{n}{4} \le (n-3)E + \eta_5(Q \mid r)\binom{n-1}{4}, \qquad
  \eta_5(Q \mid r) \ge \frac{nd - 4(n-3)d_3(r)}{n-4}.
\end{equation}
In particular, for every $n \ge 5$ and every anchor $r$ satisfying $d_3(r) \le d/8$,
\[
  \eta_5(Q \mid r) \ge \frac{d(n+3)}{2(n-4)} \ge \frac{d}{2}.
\]
Because choosing a uniform anchor $r$ followed by a uniform quintet through $r$ yields a uniform quintet, we obtain an exact dichotomy for every $n \ge 5$: either $\eta_5(Q) \ge d/4$, or strictly more than half of all anchors satisfy $d_3(r) > d/8$.

\subsection{The Four-Leaf Rooted Classification}

In a rooted triple table on four leaves $\{0,1,2,3\}$, write $f(i) \in \{0,1,2,3\} \setminus \{i\}$ for the outgroup of the triple omitting $i$. Call a pivot $w$ \emph{invalid} on the four-set if the other three leaves form a bad comparison triple in $C_w$.

\begin{lemma}[Four-leaf invalid-pivot lower bound]\label{lem:bad4}
Every bad four-set in a rooted triple table has at least two invalid pivots. Among the $3^4 = 81$ outgroup maps $f$, exactly $15$ are realizable by rooted binary trees and $66$ are bad, with $36$, $24$, and $6$ bad maps having $2$, $3$, and $4$ invalid pivots, respectively.
\end{lemma}

\begin{proof}
Because $f$ has no fixed point, its functional graph decomposes into directed cycles of length at least $2$ plus trees directed into them. Up to relabeling, the six isomorphism types are listed in Table~\ref{tab:fourleaf} by their representative tuples $(f(0), f(1), f(2), f(3))$.

\begin{table}[ht]
\centering
\caption{Complete classification of all $81$ fixed-point-free outgroup maps on four leaves.}
\label{tab:fourleaf}
\small
\begin{tabular}{@{} l r l l @{}}
\toprule
Functional graph type & Representative & Count & Invalid pivots \\
\midrule
Two $2$-cycles & $1032$ & $3$ & none (tree: $\{0,1\},\{2,3\}$) \\
One $2$-cycle, common target & $1000$ & $12$ & none (caterpillar: $0,1,\{2,3\}$) \\
One $2$-cycle, opposite targets & $1001$ & $12$ & $0, 1$ \\
One $2$-cycle with length-$2$ chain & $1002$ & $24$ & $0, 1$ \\
One $3$-cycle with tail & $1200$ & $24$ & $0, 2, 3$ \\
One $4$-cycle & $1230$ & $6$ & $0, 1, 2, 3$ \\
\bottomrule
\end{tabular}
\end{table}

The counts follow directly: $3$ pairings for two $2$-cycles; $\binom{4}{2} = 6$ choices for a single $2$-cycle times $2$ common targets, $2$ opposite targets, or $4$ chain attachments; $4 \cdot 2 \cdot 3 = 24$ for a $3$-cycle plus tail; and $3! = 6$ for a $4$-cycle (total $81$). The first two rows give the $15$ rooted binary trees. By~\eqref{eq:path-rule}, for pivot $w$ and distinct $x, y \ne w$, the weak relation $x \le y$ in $C_w$ fails precisely when $xw \mid y$, i.e., when $f(6 - w - x - y) = y$. Testing transitivity of this weak relation on each representative verifies the last column, yielding $12 + 24 = 36$ maps with $2$ invalid pivots, $24$ with $3$, and $6$ with $4$.
\end{proof}

\subsection{Rooted Repair Layers (Link 3)}

Fix a complete rooted triple table on $N \ge 12$ labels at distance $\rho > 0$ from rooted binary trees. Put $h = \lfloor\sqrt{\rho}\,N/2\rfloor$. For any subset $U$ of size $u$, work with the \emph{original} restricted table on $U$; let $B(U)$ count its bad four-sets, $B_w$ count those containing $w \in U$, and $D_w(U)$ denote the minimum number of pair edits making $C_w$ on $U \setminus \{w\}$ a total preorder (used only in the analysis). Recursively build a tree on $U$:
\begin{itemize}
\item \emph{Rule 1 (small terminals):} If $u \le h$ or $u \le 3$, stop and output an arbitrary tree (or an exact tree when $u \le 3$). Disjoint small terminals cost at most $Nh^2/6 \le \rho N^3/24$ errors in total.
\item \emph{Rule 2 (heavy-edit terminals):} Otherwise, if $\sum_{w \in U} D_w(U) \ge u^3/24$, stop and output any tree, costing at most $\binom{u}{3} \le 4\sum_{w \in U} D_w(U)$ errors.
\item \emph{Rule 3 (balanced pivot split):} Otherwise, pick a uniform $w \in U$ and let $t_i$ be the sizes of the repaired tie classes of $C_w$. As in Lemma~\ref{lem:rooted-sqrt},
\[
  \E_w\sum_i t_i^2 \le u - 1 + \frac{2}{u}\binom{u}{3} + 2\E_w[D_w(U)]
  = \frac{u^2 - 1}{3} + 2\E_w[D_w(U)] < \frac{u^2}{3} + \frac{u^2}{12} = \frac{5}{12}u^2.
\]
By Markov's inequality, strictly more than half the pivots satisfy $\sum_i t_i^2 \le \frac{5}{6}u^2$, so every child class has size at most $\sqrt{5/6}\,u$. As in Lemma~\ref{lem:rooted-sqrt}, attaching recursively constructed subtrees along a spine to $w$ incurs at most $B_w + (u-2)D_w(U)$ non-recursive errors. Minimizing this upper bound among the balanced pivots gives at most
\[
  \frac{2}{u}\sum_{w \in U}\bigl[B_w + (u-2)D_w(U)\bigr]
  \le \frac{8B(U)}{u} + 2\sum_{w \in U} D_w(U),
\]
using $\sum_w B_w = 4B(U)$.
\end{itemize}

Charging every non-Rule-1 node $U$ by $8B(U)/u + 4\sum_{w \in U} D_w(U)$ covers both Rule~2 and Rule~3. Since the resulting tree incurs at least $\rho\binom{N}{3}$ errors and $(1 - 1/N)(1 - 2/N) \ge 3/4$ for $N \ge 12$,
\begin{equation}\label{eq:rooted-charge}
  \sum_{U} \left(\frac{8B(U)}{|U|} + 4\sum_{w \in U} D_w(U)\right)
  \ge \rho\binom{N}{3} - \frac{\rho N^3}{24}
  \ge \frac{\rho N^3}{12}.
\end{equation}

Group charged nodes into layers by dyadic size $N/(2M) < u \le N/M$ ($M = 2^r \ge 1$) and recursion depth modulo $9$. Because $(5/6)^{9/2} < 1/2$, the sets $U$ in each layer are pairwise disjoint. Every charged node has $u \ge 4$ and $u > h = \lfloor\sqrt{\rho}\,N/2\rfloor$, so $M \le N/4$ and $M < 2/\sqrt{\rho}$. Summing $M^{-1/2}$ over all $9$ depth residues and all dyadic $M \ge 1$ gives at most $9/(1 - 2^{-1/2}) < 36$. Since $36/512 < 1/12$, weighted pigeonhole on~\eqref{eq:rooted-charge} yields a single disjoint layer $(M, \text{res})$ with total charge at least $\rho N^3/(512\sqrt{M})$. At least half comes from one of the two summands; using $1/u < 2M/N$, this layer satisfies
\begin{equation}\label{eq:rooted-dichotomy}
  \sum_U B(U) \ge \frac{\rho N^4}{2^{14} M^{3/2}}
  \qquad\text{or}\qquad
  \sum_U \sum_{w \in U} D_w(U) \ge \frac{\rho N^3}{2^{12}\sqrt{M}}.
\end{equation}

\subsection{Lifting Samples and the Conjugate Scale-Sum Potential (Link 4)}

Suppose $\rho \ge \varepsilon/8$ and $N \ge 12$. Set $\mathcal{S} = \mathcal{G}(N-1, 2^{16}\varepsilon^{-2/3})$, whose largest nominal scale before clipping is at least $2^{18}\varepsilon^{-2/3}$. In a single comparison trial at scale $s \in \mathcal{S}$, pick a uniform pivot $w$ among the $N$ labels and a uniform $s$-subset $S$ of the remaining $N-1$ labels, and write $P_s$ for the probability that $C_w|_S$ contains a bad triple.

\begin{lemma}[Conjugate scale-sum lower bound]\label{lem:scalesum}
If a rooted triple table on $N \ge 12$ labels has distance $\rho \ge \varepsilon/8$, then
\begin{equation}\label{eq:scalesum}
  \sum_{s \in \mathcal{S}} \frac{P_s}{s^{3/2}} \ge 2^{-41}\rho.
\end{equation}
\end{lemma}

\begin{proof}
Fix the disjoint layer $(M, \text{res})$ satisfying~\eqref{eq:rooted-dichotomy}. We handle the two branches separately.

\emph{Case 1: Bad four-sets dominate.} Since $M < 2/\sqrt{\rho} \le 2^{5/2}\varepsilon^{-1/2} \le 2^{16}\varepsilon^{-2/3}$, the scale $s = \min(N-1, 4M)$ lies in $\mathcal{S}$, and $M \le N/4$ implies $s \ge M$. For each $w$ in a layer node $U$, let $b_w$ count bad comparison triples in $C_w$ inside $U \setminus \{w\}$ (put $b_w = 0$ outside the layer). By Lemma~\ref{lem:bad4}, $\sum_w b_w \ge 2\sum_U B(U)$. Conditional on $w$, apply Lemma~\ref{lem:hypergeom} with $K = N-1$ and $D = N/M$. Then $Ds/K \le 4N/(N-1) < 5$, so $V \le 1 + 15 + 37.5 < 54$ and $\mu_w \le (Ds/K)^3/6 \le 125/6$. By~\eqref{eq:paley}, the conditional hit probability is at least $\mu_w / (\mu_w + V) \ge \mu_w / 80$. Averaging over $w$ and using $(s)_3/(N-1)_3 \ge (s/N)^3/4$ gives
\[
  \frac{P_s}{s^{3/2}}
  \ge \frac{2\sum_U B(U)}{80N}\,\frac{s^{3/2}}{4N^3}
  \ge \frac{\rho}{160 \cdot 2^{14}}\left(\frac{s}{M}\right)^{3/2}
  \ge 2^{-22}\rho.
\]

\emph{Case 2: Preorder edits dominate.} For each $w$ in its unique layer node $U$ of size $u$, put $k_w = u - 1 \ge 3$ and $a_w = D_w(U)/\binom{k_w}{2} \in [0, 1]$ (put $a_w = 0$ off the layer). Because $k_w \le N/M$, the second branch of~\eqref{eq:rooted-dichotomy} gives
\[
  \E_w[a_w] \ge \frac{2M^2}{N^3}\sum_U\sum_{w \in U} D_w(U) \ge 2^{-11}\rho M^{3/2}.
\]
Define the retained pivot set $J = \{w : a_w \ge 2^{-12}\rho M^{3/2}\}$. Since pivots outside $J$ contribute at most the threshold to the expectation, $\E_w[a_w\mathbf{1}_J] \ge 2^{-12}\rho M^{3/2}$.

For each $w \in J$, note that $0 < a_w \le 1$, so Lemma~\ref{lem:comp-sample} applies to $C_w$ on its $k_w$ local labels with $\alpha = a_w$, producing a local sample size $t_w \ge 3$ and local hit probability $p_w$ satisfying
\[
  p_w \ge 2^{-20} a_w t_w^{3/2}, \qquad
  t_w \le 8 a_w^{-2/3} \le 8\bigl(2^{-12}\rho M^{3/2}\bigr)^{-2/3} = \frac{2^{11}\rho^{-2/3}}{M}.
\]
Let $s_w$ be the smallest power of two at least $16 M t_w$, clipped at $N-1$. Before clipping, $s_w \le 32 M t_w \le 2^{16}\rho^{-2/3} \le 2^{18}\varepsilon^{-2/3}$ (using $\rho \ge \varepsilon/8$), so $s_w \in \mathcal{S}$ in all cases.

Let $Y$ count how many of the $k_w$ local labels fall into a uniform outer $s_w$-subset of $N-1$ labels. If $s_w = N-1$, then $Y = k_w \ge t_w$ surely. Otherwise $k_w = u - 1 \ge u/2 > N/(4M)$, whence $\lambda = \E[Y] = s_w k_w/(N-1) \ge 4t_w$. Since membership indicators are negatively correlated ($(s_w)_2/(N-1)_2 \le (s_w/(N-1))^2$), $\Var(Y) \le \lambda$, and Chebyshev's inequality gives
\[
  \Prb[Y < t_w] \le \frac{\lambda}{(\lambda - t_w)^2} \le \frac{16}{9\lambda} \le \frac{4}{9t_w} < \frac{1}{2}.
\]
Conditioned on any value $Y \ge t_w$, a uniform $t_w$-subset of the intersection is uniformly distributed over the $k_w$ local labels by permutation symmetry, and any bad triple inside it persists in the outer sample. Thus the outer conditional hit probability $P_{s_w}(w)$ is at least $p_w / 2$. Retaining only term $s_w$ for each $w \in J$ (and setting the integrand to $0$ off $J$),
\[
  \sum_{s \in \mathcal{S}}\frac{P_s}{s^{3/2}}
  = \E_w\sum_{s \in \mathcal{S}}\frac{P_s(w)}{s^{3/2}}
  \ge \E_w\left[\mathbf{1}_J\,\frac{p_w}{2(32 M t_w)^{3/2}}\right]
  \ge \frac{2^{-21}}{32^{3/2} M^{3/2}}\,\E_w[a_w\mathbf{1}_J]
  \ge 2^{-41}\rho.
\]
Both $t_w^{3/2}$ and $M^{3/2}$ cancel exactly without bucketing either the inner or outer scales.
\end{proof}

\subsection{Full Quartet Tester, Soundness, and Distance-Query Comparison}\label{sec:distance-compare}

\begin{proof}[Proof of Theorem~\ref{thm:quartet-upper}]
If $n \le 12$, query all $\binom{n}{4} \le 495$ quartets and check directly against the finitely many binary trees on $n$ leaves (for $n = 4$, every split is realizable). For $n \ge 13$, set $N = n - 1 \ge 12$ and let $\mathcal{S} = \mathcal{G}(N-1, 2^{16}\varepsilon^{-2/3})$. Run $\lceil\ln(1/\delta)\rceil$ independent rounds with fresh randomness across all steps, scales, trials, and rounds; reject on any witness, otherwise accept. Each round performs:
\begin{enumerate}
\item Sample $\lceil 8/\varepsilon\rceil$ independent uniform quintets, query all $5$ quartets of each, and reject if any quintet fails to match one of the $15$ five-leaf trees.
\item For each $s \in \mathcal{S}$, run $R(s) = \lceil 2^{46}/(\varepsilon s^{3/2})\rceil$ independent trials: pick a uniform anchor $r$, a uniform pivot $w \ne r$, and a uniform $s$-subset $S$ avoiding $\{r, w\}$; query $Q(\{r, w, x, y\})$ for every pair $\{x,y\} \subset S$ (which yields the table $C_w|_S$ of $R_r$ by~\eqref{eq:anchor-root} and~\eqref{eq:path-rule}); reject if $C_w|_S$ contains a bad triple.
\end{enumerate}

Every consistent quartet system passes with probability $1$, establishing perfect completeness. Suppose $d \ge \varepsilon$. By the Link~1 dichotomy~\eqref{eq:link1}, either $\eta_5(Q) \ge d/4$—in which case Step~1 misses with probability at most $(1 - d/4)^{\lceil 8/\varepsilon\rceil} \le e^{-2}$—or strictly more than half of all anchors satisfy $d_3(r) > d/8$. In the latter case, writing $P_s(r)$ for the scale-$s$ hit probability in $R_r$ and $\overline{P}_s = \E_r[P_s(r)]$, Lemma~\ref{lem:scalesum} gives
\[
  \sum_{s \in \mathcal{S}}\frac{\overline{P}_s}{s^{3/2}}
  = \E_r\sum_{s \in \mathcal{S}}\frac{P_s(r)}{s^{3/2}}
  \ge \frac{1}{2}\cdot 2^{-41}\cdot\frac{d}{8}
  = 2^{-45}d.
\]
For a fixed input, trials are independent functions of independent random draws (even when queried entries overlap), so the miss probability of Step~2 in one round is
\[
  \prod_{s \in \mathcal{S}}(1 - \overline{P}_s)^{R(s)}
  \le \exp\left(-\sum_{s \in \mathcal{S}} R(s)\overline{P}_s\right)
  \le \exp\left(-2^{46}\cdot 2^{-45}\frac{d}{\varepsilon}\right)
  \le e^{-2}.
\]
Amplifying across $\lceil\ln(1/\delta)\rceil$ rounds reduces the error to at most $\delta^2 \le \delta$.

Step~1 uses $5\lceil 8/\varepsilon\rceil$ queries per round. By the geometric sum bound of Section~\ref{sec:alt-schedule} with $T = 2^{16}\varepsilon^{-2/3}$, Step~2 uses at most
\[
  \frac{1}{2}\sum_{s \in \mathcal{S}}\bigl(s^2 + 2^{46}\varepsilon^{-1}\sqrt{s}\bigr)
  = O(\varepsilon^{-4/3})
\]
queries per round, including ceiling rounding on the clipped last scale. Checking comparison triples is cubic in $s$, sampling distinct labels uses partial random permutations, and tree enumeration is confined to $n \le 12$. Hence the tester runs in polynomial time with query cost $O(\varepsilon^{-4/3}\ln(1/\delta))$.
\end{proof}

\begin{remark}[Contrast with ultrametric triangle-degree packing]
In~\cite[\S\S 4.1--4.3]{KolbePandey2026}, Kolbe and Pandey pack edge-disjoint bad ultrametric triangles and use Lemma~15, where the largest distance entry orders two triangles sharing one vertex and forces an edge of the larger-maximum triangle into a further violation. No analogous arbitrary-ordering guarantee holds for directed cycles in a tournament: let $T$ be the directed cycle $v \to a \to b \to v$, let $c$ precede all of $T$, let $d$ follow all of $T$, and orient $d \to c$. Then $c \to v \to d \to c$ is another cycle sharing $v$ with $T$, yet every edge of $T$ forms a transitive triangle with $c$ and with $d$ (while $\{c, d, a\}$ is cyclic). Our proof bypasses edge-disjoint packing entirely via weighted recursion layers and the conjugate $3/2$-potential.
\end{remark}

\section{Log-Free Two-Sided Lower Bound and Two-Edge Obstruction (Proof of Theorem~\ref{thm:twosided})}\label{sec:twosided}

\begin{theorem}[Log-free two-sided lower bound]\label{thm:twosided}
Let $0 < \varepsilon \le 1/64$, and set
\[
  t = \lfloor(8\varepsilon)^{-1/3}\rfloor, \qquad
  b = t^2, \quad s = t, \quad m = bs = t^3, \quad \alpha = \frac{1}{4096}.
\]
For every integer $n \ge 1000m\ln(100m)$, any randomized nonadaptive tester that accepts every member with probability at least $2/3$ and rejects every $\varepsilon$-far input with probability at least $2/3$ must make worst-case query count $q$ satisfying
\begin{align*}
  q &> \alpha t^4 \ge 2^{-20}\varepsilon^{-4/3} && \text{for tournament transitivity or total preorders}, \\
  q &> \frac{\alpha t^4}{6} \ge \frac{2^{-20}}{6}\,\varepsilon^{-4/3} && \text{for full quartet consistency}.
\end{align*}
\end{theorem}

Because $(8\varepsilon)^{-1/3} \ge 2$, we have $t \ge \varepsilon^{-1/3}/4$ and hence $\alpha t^4 \ge 2^{-20}\varepsilon^{-4/3}$. There is no divisibility restriction on $n$. For $t < 8$ (equivalently $\varepsilon > 1/4096$), the bound reduces to $q \ge 1$ (and through $t = 12$ for quartets); heavy vertices under the small-budget assumption first appear at $t \ge 46$.

\subsection{Hard Distributions and Farness}\label{sec:hard-dist}

Draw $x_v \sim \Unif[0, 1)$ independently for all $v \in [n]$. Partition $[0,1)$ into $m$ equal half-open \emph{fine blocks} $B_j$ with fine label $j_v = 1 + \lfloor m x_v\rfloor \in [m]$, and into $b$ equal \emph{coarse bins} $I_k = [(k-1)/b, k/b)$ of $s$ consecutive fine blocks each, with coarse label $c_v = 1 + \lfloor b x_v\rfloor \in [b]$. Conditional on the fine labels, the offsets $m x_v - (j_v - 1)$ are independent $\Unif[0,1)$.
\begin{itemize}
\item Under $\mu^-$ (YES), orient every pair from smaller to larger $x_v$ (almost surely distinct).
\item Under $\mu^+$ (NO), orient pairs across distinct fine blocks from smaller to larger fine label, and assign each pair inside a common fine block a fresh independent fair direction sampled once for the entire input.
\end{itemize}
These tournaments serve directly for tournament transitivity and total preorders (with no ties). For quartets, apply a single deterministic rule to the six pair directions on each four-set: if the six directions form a transitive tournament, split the first two from the last two in that order; otherwise split the first two from the last two in increasing order of vertex names. Under $\mu^-$ this produces the caterpillar tree ordered by $x_v$. In particular, a quartet transcript is a fixed function of the queried four-sets and their underlying pair directions, including when pairs recur across quartets.

\begin{lemma}[Farness of $\mu^+$]\label{lem:farness}
Under the hypotheses of Theorem~\ref{thm:twosided}, an input drawn from $\mu^+$ is $\varepsilon$-far with probability at least $99/100$ in all three models.
\end{lemma}

\begin{proof}
Set $w = n/m \ge 1000\ln(100m)$ and $u_0 = \lceil 0.9w\rceil \ge 128$ (since $m \ge 8$). Each block size is $\Bin(n, 1/m)$; the lower-tail Chernoff bound at deviation $1/10$ bounds the probability that any block has size below $u_0$ by $m e^{-w/200}$. Conditional on the fine labels, any fixed linear order disagrees with a NO block of size $u \ge 128$ on $\Bin(\binom{u}{2}, 1/2)$ pairs; Hoeffding's inequality at deviation $\binom{u}{2}/4$ and a union bound over all $u! \le u^u$ linear orders bound the probability of fewer than $\binom{u}{2}/4$ disagreements by $u!\exp(-u(u-1)/16) \le e^{-u}$ (since $\ln u + 1 \le (u-1)/16$ for $u \ge 128$). Breaking ties cannot increase disagreements against strict directions, so total preorders satisfy the same bound. The combined failure probability is at most $m e^{-w/200} + m e^{-0.9w} \le 2m(100m)^{-5} < 1/100$.

On the complementary event, any preorder errs on at least $m\binom{u_0}{2}/4$ pairs. For quartets, fixing $i < j < \ell$, $a \in B_i$, and $z \in B_\ell$, any proposed tree projects $B_j$ onto the $a$--$z$ path as a total preorder whose quartet splits on $\{a,z,x,y\}$ ($x,y \in B_j$) agree with the transitive NO restriction only when the projection matches $x \to y$; hence the tree errs on at least $\binom{|B_j|}{2}/4$ quartets for these anchors. Summing over all disjoint anchor-block choices gives at least $\binom{m}{3}u_0^2\binom{u_0}{2}/4$ quartet errors. Using monotonicity of $x(x-1)/2$ for $x \ge 1$, $u_0 \ge 0.9w \ge 128$, $m \ge 8$, and $\binom{n}{d} \le n^d/d!$, the pair and quartet distance lower bounds are
\[
  \frac{0.9^2}{4m}\left(1 - \frac{1}{0.9w}\right) > \frac{1}{8m}, \qquad
  \frac{0.9^4}{2m}\left(1 - \frac{1}{m}\right)\left(1 - \frac{2}{m}\right)\left(1 - \frac{1}{0.9w}\right) > \frac{1}{8m}.
\]
Since $m = t^3 \le 1/(8\varepsilon)$, both exceed $\varepsilon$.
\end{proof}

\subsection{The Solitary-Heavy Midpoint Hybrid}

Fix the tester's coins. Let $G$ be the simple graph of queried pairs (or, for quartets, the 2-shadow of all six pairs in each queried four-set), with $M = |E(G)|$ edges ($M \le q$ for pairs, $M \le 6q$ for quartets). Assume $M \le \alpha b^2 = \alpha t^4$ (if $M = 0$ the transcripts coincide). Restrict to $V(G)$ and set
\[
  \Delta = \frac{b}{2}, \qquad
  H = \{v : \deg_G(v) \ge \Delta\}, \qquad
  L = V(G) \setminus H, \qquad
  R = |H| \le \frac{2M}{\Delta} \le 4\alpha b.
\]
Call $H$ \emph{heavy} and $L$ \emph{light}; every light vertex has at most $\lceil\Delta\rceil - 1 < \Delta$ neighbors. Heavy vertices can exist only when $\alpha b^2 \ge b/2$, i.e., $t \ge 46$.

Notice that requiring all heavy fine labels to be distinct would fail: $\lfloor\alpha b\rfloor$ disjoint stars of degree $\lceil b/2\rceil$ fit the edge budget yet have $\Prb[\text{distinct heavy fine labels}] \le \exp(-R(R-1)/(2m)) \to 0$ because $b^2/m = t \to \infty$. Instead, call a heavy vertex \emph{solitary} if no other heavy shares its fine label. Define the hybrid $\widetilde{\mu}^-$ (which may depend on $G$, while $\mu^-, \mu^+$ do not) by moving each solitary heavy to the midpoint of its fine interval, leaving all repeated heavies and all lights unchanged, and evaluating the YES rule. Heavy order and all fine and coarse labels are preserved.

Condition on all fine labels, and define two events:
\begin{itemize}
\item $\mathcal{C}$ excludes any monochromatic two-edge path with light center and distinct endpoints.
\item $\mathcal{D}_*$ excludes three heavies in one fine block, and excludes any heavy-light edge whose endpoints share a fine block with a second heavy.
\end{itemize}
Every specified triple is monochromatic with probability $1/m^2$. Since $\sum_{v \in L}\binom{\deg_G(v)}{2} \le M\Delta$, union bounds give
\[
  \Prb[\mathcal{C}^c] \le \frac{M\Delta}{m^2}, \qquad
  \Prb[\mathcal{D}_*^c] \le \frac{\binom{R}{3} + M(R-1)_+}{m^2},
\]
where $x_+ = \max(x, 0)$. On $\mathcal{C} \cap \mathcal{D}_*$, inspect every within-block edge: (1) a light-light edge compares two private independent offsets ($\mathcal{C}$ prevents either endpoint from appearing in another within-block edge); (2) a heavy-light edge touches a solitary heavy ($\mathcal{D}_*$), comparing a private light offset to $1/2$, with distinct edges at the same heavy using independent light offsets; (3) a heavy-heavy edge compares two unmodified private offsets, as $\mathcal{D}_*$ excludes a third heavy or any light neighbor in that block. Thus the entire within-block edge vector consists of independent fair bits exactly as under $\mu^+$, while cross-block directions agree deterministically. Since the transcript $\Pi$ is the same function of the edge vector in both models, averaging over fine labels yields (using $m^2 = b^3$)
\begin{equation}\label{eq:tv-hybrid-no}
  \TV\bigl(\Pi(\widetilde{\mu}^-), \Pi(\mu^+)\bigr)
  \le \frac{M\Delta + MR + R^3/6}{m^2}
  \le \frac{\alpha}{2} + 4\alpha^2 + \frac{(4\alpha)^3}{6}.
\end{equation}

\subsection{Coarse-Bin Component Transport and Weighted Path Moments}

We now compare $\mu^-$ and $\widetilde{\mu}^-$ without conditioning on $\mathcal{C}$, $\mathcal{D}_*$, or any light fine labels. First condition on the original heavy positions and the vector $\mathcal{B}$ of coarse light labels (identically distributed in both experiments). Conditional on this data, the light coordinates are independent with law $\bigotimes_{v \in L} \Unif(I_{c_v})$.

In each coarse bin $k$, let $r_k$ be its heavy count, let $T_k$ be the lights belonging to connected components of the induced graph on bin $k$ that meet at least one heavy, and put $N_k = |T_k|$. Rescale bin $k$ to $[0,1]$, sort its original heavy positions $a_1 < \dots < a_r$ and hybrid positions $z_1 < \dots < z_r$ ($r = r_k$), and adjoin $a_0 = z_0 = 0$, $a_{r+1} = z_{r+1} = 1$. Let $\phi_k$ be the strictly increasing piecewise-linear bijection mapping $a_i \mapsto z_i$ affinely between consecutive knots. Apply $\phi_k$ to all heavies and to $T_k$, leaving $L \setminus T_k$ fixed. Every edge of $G$ preserves its order: cross-bin edges stay in their bins, edges touching a heavy lie in a heavy-meeting component so both ends move via $\phi_k$, and within-bin light-light edges share a component so both ends are either fixed or mapped by $\phi_k$. Because all six pairs of every queried quartet lie in $E(G)$, the entire order on every queried four-set is preserved (unqueried light pairs may cross).

Setting $p_i = a_{i+1} - a_i$ and $q_i = z_{i+1} - z_i$, each transported light in bin $k$ independently acquires piecewise-constant density $f(y) = p_i/q_i$ on $[z_i, z_{i+1})$ relative to $\Unif[0,1)$, with chi-square divergence
\begin{equation}\label{eq:bin-chi2}
  B_0 = \chi^2(f \| 1) = \sum_{i=0}^{r} \frac{(p_i - q_i)^2}{q_i}.
\end{equation}

\begin{lemma}[Weighted transport moments]\label{lem:transport-moments}
For $a \in \{2, 3\}$,
\begin{equation}\label{eq:transport-moments}
  \E\left[\sum_{k=1}^{b} N_k r_k^a\right] \le \frac{4M}{b}.
\end{equation}
\end{lemma}

\begin{proof}
If $R = 0$ both sides vanish. Otherwise put $\rho = 1/b$ and let $M_{HL} \le M$ count heavy-light edges. Every vertex $v \in T_k$ ends a simple witnessing path starting at its last heavy vertex followed by $\ell \ge 1$ lights in bin $k$. Since every light has strictly fewer than $\Delta$ neighbors, at most $M_{HL}\Delta^{\ell-1}$ such paths exist, and each lies in bin $k$ with probability $\rho^{\ell+1}$. Conditional on a fixed path lying in bin $k$, the heavy count $r_k$ has law $1 + X$ with $X \sim \Bin(R-1, \rho)$ (no other heavy was constrained). Summing over $\ell \ge 1$ with $\Delta\rho = 1/2$ gives
\[
  \E[N_k r_k^a] \le \frac{M_{HL}\rho^2}{1 - \Delta\rho}\,\E\bigl[(1 + X)^a\bigr] = 2M_{HL}\rho^2\,\E\bigl[(1+X)^a\bigr].
\]
Writing $u = R-1$, we have $u\rho \le 4\alpha = 1/1024$, so $\E[(1+X)^2] = 1 + 3u\rho + (u)_2\rho^2 \le 2$ and $\E[(1+X)^3] = 1 + 7u\rho + 6(u)_2\rho^2 + (u)_3\rho^3 \le 2$. Summing over the $b$ bins gives~\eqref{eq:transport-moments}.
\end{proof}

\subsection{Spacings and Offset-Averaged Hellinger Cancellation}\label{sec:hellinger}

Fix the coarse vector $\mathcal{B}$. In a bin with $r \ge 1$ heavies, their local fine labels $J_1, \dots, J_r$ are i.i.d.\ uniform on $[s]$, and their offsets within their fine intervals are i.i.d.\ $\Unif[0,1)$. Define the minimum distinct gap using \emph{all} heavy labels in the bin:
\[
  d_{\mathrm{gap}} = \min\Bigl(\{J_i,\, s+1-J_i : 1 \le i \le r\} \cup \{|J_i - J_j| : i < j,\ J_i \ne J_j\}\Bigr) \in [s].
\]
Gaps with two fixed endpoints contribute $0$ to~\eqref{eq:bin-chi2}. Every other gap satisfies $|p_i - q_i| \le 1/s$; if its endpoint labels differ by $g \ge d_{\mathrm{gap}}$ (or boundary distance $g$), at least one endpoint is a midpoint so $q_i \ge (g - 1/2)/s \ge g/(2s)$. Hence each of the at most $r + 1$ terms in~\eqref{eq:bin-chi2} is at most $2/(sg) \le 2/(sd_{\mathrm{gap}})$. Thus for every realization $\theta$ of the solitary heavy offsets,
\begin{equation}\label{eq:spacing-env}
  B_0(\theta) \le B := \frac{2(r+1)}{s\, d_{\mathrm{gap}}}, \qquad
  \Prb[d_{\mathrm{gap}} = j \mid \mathcal{B}] \le \frac{2r + 2\binom{r}{2}}{s} = \frac{r(r+1)}{s}
\end{equation}
for every $j \in [s]$ (by a union bound over boundary distances and pairs). Crucially, $B$ depends only on the heavy fine labels and not on $\theta$. (Notice that bounding $\E[B_0 \mid \mathcal{B}]$ directly by Pinsker's inequality would sum $1/j$ up to $s$ and lose a factor $\sqrt{H_s} = \Theta(\sqrt{\ln s})$; averaging over $\theta$ first eliminates this logarithm.)

Retain as common side information $W$ only $\mathcal{B}$, every heavy fine label, and the original positions of heavies sharing a fine block with another heavy. Conditional on $W$, the solitary heavy offsets $\theta$ are i.i.d.\ $\Unif[0,1)$ independent of all lights, all target knots $z_i$ and the sorted heavy identities are fixed, and $B$ is $W$-measurable (set $B = 0$ if $r = 0$). Writing $Y$ for the original light vector and $Y'$ for the transported light vector, the pointwise order-preservation property gives a common transcript function $g(W, \cdot)$ with $\Pi(\widetilde{\mu}^-) = g(W, Y)$ and $\Pi(\mu^-) = g(W, Y')$.

\begin{proof}[Proof of Theorem~\ref{thm:twosided}]
Fix $W$ and consider one bin with $N = N_k$ transported lights and $r = r_k$ heavies. Since every solitary knot has mean its midpoint and fixed knots equal their targets, $\E_\theta[a_i] = z_i$, hence $\E_\theta[p_i] = q_i$ and $\E_\theta[f_\theta(y)] = 1$ almost everywhere. Conditional on $W$, the transported lights in this bin form a mixture $P$ of product measures with common hidden $\theta$: its density relative to the uniform product $U$ is $dP/dU = \E_\theta[f_\theta^{\otimes N}]$. Distinct bins are conditionally independent given $W$.

Use squared Hellinger distance $h^2(P, U) = 1 - \int \sqrt{dP\,dU}$, which satisfies $h^2(P, U) \le \min\{1, \chi^2(P \| U)/2\}$. Let $\theta'$ be an independent copy of $\theta$ and put
\[
  Z = \int_0^1 (f_\theta(y) - 1)(f_{\theta'}(y) - 1)\,dy.
\]
By independence and pointwise centering $\E_\theta[f_\theta] = 1$, we have $\E[Z] = 0$. By Cauchy--Schwarz and~\eqref{eq:spacing-env}, $|Z| \le \sqrt{B_0(\theta)B_0(\theta')} \le B$ uniformly. Because all finitely many target gaps $q_i$ are strictly positive almost surely given $W$, expanding the squared mixture density and integrating the $N$ coordinates separately yields
\[
  1 + \chi^2(P \| U) = \E_{\theta,\theta'}\left[\left(\int_0^1 f_\theta f_{\theta'}\right)^N\right] = \E_{\theta,\theta'}\bigl[(1 + Z)^N\bigr].
\]
The linear term $N\,\E[Z]$ vanishes identically for every $N$ (in particular, for $N = 1$ the mixture is exactly uniform). Using $|\E[Z^\ell]| \le B^\ell$ and $\binom{N}{\ell} \le N^\ell/\ell!$, whenever $NB \le 1$ we obtain
\[
  \chi^2(P \| U) = \sum_{\ell=2}^{N}\binom{N}{\ell}\E[Z^\ell] \le \sum_{\ell \ge 2}\frac{(NB)^\ell}{\ell!} \le (e - 2)(NB)^2,
\]
and hence $h^2(P, U) \le \min\{1, (NB)^2\}$ for all $NB \ge 0$.

Put $D_k = h^2(P_k, U_k)$ for bin $k$. Since $N, r$ are $\mathcal{B}$-measurable and $\mathcal{B}$ is part of $W$, the tower property and~\eqref{eq:spacing-env} give, for $r \ge 1$ and $A_0 = 2N(r+1)/s$,
\[
  \E[D_k \mid \mathcal{B}]
  \le \E\bigl[\min\{1, (NB)^2\} \mid \mathcal{B}\bigr]
  \le \frac{r(r+1)}{s}\sum_{j=1}^{s}\min\!\left\{1, \frac{A_0^2}{j^2}\right\}.
\]
For any $A_0 > 0$, the decreasing function $x \mapsto \min\{1, (A_0/x)^2\}$ on $(0, \infty)$ integrates to $2A_0$ (splitting at $A_0$), which upper-bounds its sum over positive integers (and both sides vanish at $A_0 = 0$). Therefore,
\begin{equation}\label{eq:hellinger-bin}
  \E[D_k \mid \mathcal{B}] \le \frac{4Nr(r+1)^2}{s^2} \le \frac{16 N r^3}{s^2},
\end{equation}
which also holds for $r = 0$. Because affinities multiply across independent bins and average over the common marginal of $W$ (with untouched lights contributing affinity $1$),
\[
  h^2\bigl(\mathcal{L}(W, Y'),\, \mathcal{L}(W, Y)\bigr)
  = \E\left[1 - \prod_{k=1}^{b}(1 - D_k)\right]
  \le \E\sum_{k=1}^{b} D_k
  \le \frac{16}{s^2}\,\E\sum_{k=1}^{b} N_k r_k^3.
\]
Using $\TV \le \sqrt{2h^2}$, data processing through $g(W, \cdot)$, and Lemma~\ref{lem:transport-moments} ($a = 3$) with $m = bs$,
\[
  \TV\bigl(\Pi(\mu^-), \Pi(\widetilde{\mu}^-)\bigr)
  \le \sqrt{\frac{32}{s^2}\,\E\sum_{k=1}^{b} N_k r_k^3}
  \le \sqrt{\frac{128Mb}{m^2}} \le \sqrt{128\alpha}.
\]
Combining with~\eqref{eq:tv-hybrid-no} via the triangle inequality gives, for every fixed choice of coins with $M \le \alpha t^4$,
\[
  \TV\bigl(\Pi(\mu^-), \Pi(\mu^+)\bigr)
  \le \sqrt{128\alpha} + \frac{\alpha}{2} + 4\alpha^2 + \frac{(4\alpha)^3}{6}
  < 0.177.
\]
Averaging over coins preserves this upper bound on $\Prb_{\mu^+}[\text{reject}] - \Prb_{\mu^-}[\text{reject}]$. Yet Lemma~\ref{lem:farness} and the tester's guarantees imply
\[
  \Prb_{\mu^+}[\text{reject}] - \Prb_{\mu^-}[\text{reject}]
  \ge \frac{2}{3}\cdot\frac{99}{100} - \frac{1}{3} > 0.326,
\]
a contradiction. Thus $M > \alpha t^4$, proving Theorem~\ref{thm:twosided}.
\end{proof}

\subsection{A Two-Edge Cherry Obstruction to Exact Forest Matching}

In the two-sided ultrametric lower bound of Kolbe and Pandey~\cite[remark after Theorem~12, proof of Corollary~26, and \S 10.3]{KolbePandey2026} (building on the random-block construction of Bao, Kannan, and Waingarten~\cite[\S 6.2]{BKW2025}), YES distances inside a block encode XORs of independent fair vertex bits while NO uses independent fair edge bits, so every forest induces identical YES and NO distributions. Even a two-edge path breaks this for comparisons: in a uniform linear order, the center precedes both ends with probability $1/3$, versus $1/4$ for independent directions. The next proposition shows that this obstruction is universal for comparison tables.

\begin{proposition}[Two-edge cherry obstruction]\label{prop:cherry}
Any probability distribution over comparison tables on $n \ge 3$ labels whose two-edge marginals on every triple agree with those of some distribution supported on total preorders must itself be supported on total preorders.
\end{proposition}

\begin{proof}
Call the two comparisons incident to a chosen center vertex of a triple a \emph{cherry}, writing $+$ if the center precedes the other vertex, $-$ if it follows, and $0$ for a tie. On unordered sign pairs define
\[
  \phi(+,+) = \phi(-,-) = -1, \qquad
  \phi(+,-) = 2, \qquad
  \phi(0,0) = 0, \qquad
  \phi(0,+) = \phi(0,-) = \frac{1}{2}.
\]
Sum $\phi$ over the three centers of a triple. A strict linear order scores $-1 + 2 - 1 = 0$, whereas a directed $3$-cycle scores $6$. With one tie, the two tied vertices each contribute $1/2$, and the third contributes $-1$ if it compares identically to both (a total preorder, total $0$) or $2$ otherwise (total $3$). With two ties the score is $0 + 1/2 + 1/2 = 1$, and three ties score $0$. Thus across all $27$ labeled triple patterns, the $13$ total preorders score $0$, while the $14$ non-preorders score $6$, $3$, or $1$ ($2$, $6$, and $6$ patterns, respectively).

Because the expected score on each triple depends only on its three cherry marginals, any distribution matching every cherry marginal of a distribution on total preorders has expected score $0$—hence score $0$ almost surely—on every triple. With finitely many triples, simultaneous triple consistency implies global transitivity almost surely.
\end{proof}

Proposition~\ref{prop:cherry} rules out exact within-block forest matching for any NO comparison distribution that violates transitivity with positive probability (it makes no assertion about arbitrary quartet distributions). That is why Theorem~\ref{thm:twosided} replaces exact forest agreement with a query-dependent midpoint hybrid and offset-averaged Hellinger cancellation.

\section{Direct One-Sided Lower Bound for Full Quartets (Proof of Theorem~\ref{thm:onesided-quartet})}\label{sec:onesided-quartet}

For one-sided nonadaptive full quartet testing, a short self-contained random-block argument yields $\Omega(\varepsilon^{-4/3})$ in a broader size regime ($n \ge 60m$, without the $\ln(100m)$ factor of Theorem~\ref{thm:twosided}).

\begin{theorem}[Direct one-sided full quartet lower bound]\label{thm:onesided-quartet}
Let $0 < \varepsilon \le 1/30$, $m = \lfloor 1/(5\varepsilon)\rfloor$, and $n = 3mr$ for any integer $r \ge 1$. Any one-sided nonadaptive tester for full quartet consistency with rejection probability at least $2/3$ on every $\varepsilon$-far input requires strictly more than $m^{4/3}/96$ quartet queries in the worst case.
\end{theorem}

\subsection{The Construction \texorpdfstring{$Q_{\mathrm{TC}}(m, 3r)$}{Q\_TC(m, 3r)} and Forest Completion}

Partition $[n]$ ($n = 3mr$, $m \ge 6$, $r \ge 1$) into $m$ blocks $B_1, \dots, B_m$ of size $3r$, and split each $B_j$ into three sub-blocks $B_{j,1}, B_{j,2}, B_{j,3}$ indexed by $\mathbb{Z}/r\mathbb{Z}$. Let $T_j$ be the tournament on $B_j$ orienting $B_{j,1} \to B_{j,2} \to B_{j,3} \to B_{j,1}$ and ordering each sub-block linearly. Define $Q_{\mathrm{TC}}(m, 3r)$ on every four-set $Y$:
\begin{itemize}
\item \emph{Case 1 ($\max_j |Y \cap B_j| \le 2$):} If $Y = \{a, b, x, y\}$ with $a \in B_i$, $x,y \in B_j$, $b \in B_\ell$ and $i < j < \ell$, set $Q(Y) = ax \mid yb$ if $x \to y$ in $T_j$ and $ay \mid xb$ otherwise. In all other subcases, return the unique caterpillar split consistent with $B_1 < \dots < B_m$ (which does not depend on any intra-block order).
\item \emph{Case 2 ($\max_j |Y \cap B_j| \ge 3$):} If $T_j[Y \cap B_j]$ is transitive, return the caterpillar split consistent with $B_1 < \dots < B_m$ and $T_j[Y \cap B_j]$; otherwise use a fixed fallback linear order respecting $B_1 < \dots < B_m$.
\end{itemize}

For every $i < j < \ell$, $a \in B_i$, and $b \in B_\ell$, the Latin-square triples $(u, v, u + v \bmod r)$ partition the $3r^2$ cross-subblock edges of $T_j$ into $r^2$ pair-disjoint directed $3$-cycles. As in Lemma~\ref{lem:farness}, any binary tree projects $B_j$ onto the $a$--$b$ path as a total preorder and must err on at least one quartet from each cycle. These $\binom{m}{3}(3r)^2 r^2$ triples of quartets are pairwise disjoint, giving
\[
  d(Q_{\mathrm{TC}}) \ge \frac{\binom{m}{3}(3r)^2 r^2}{\binom{3mr}{4}}
  \ge \frac{4}{9m}\left(1 - \frac{1}{m}\right)\left(1 - \frac{2}{m}\right)
  > \frac{1}{5m} \ge \varepsilon \qquad (m \ge 6).
\]

\begin{lemma}[Forest consistency and trace cycle bound]\label{lem:trace-cycle}
Let $\mathcal{H}$ be a query set of $q$ four-sets with $2$-shadow $G(\mathcal{H})$ having $M \le 6q$ edges.
\begin{enumerate}
\item If $G(\mathcal{H})[B_j]$ is a forest for every $j \in [m]$, then $Q_{\mathrm{TC}}|_{\mathcal{H}}$ is displayed by a caterpillar tree.
\item Let $G$ be any simple graph on $n = m s_0$ vertices with $M$ edges, partitioned uniformly into $m$ labeled blocks of size $s_0$. If $\beta = M/m^{4/3} \le 1/16$, then $\Prb[\exists j : G[B_j] \text{ has a cycle}] \le \beta^{3/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if every $G(\mathcal{H})[B_j]$ is acyclic, no queried four-set can have three leaves in one block (they would span a triangle in $G(\mathcal{H})[B_j]$). Orienting each forest $G(\mathcal{H})[B_j]$ by $T_j$ yields a DAG extending to a linear order $\prec_j$ on $B_j$; concatenating $\prec_1, \dots, \prec_m$ gives a caterpillar tree displaying every $Y \in \mathcal{H}$.

For~(2), by the trace bound~\eqref{eq:trace-cycles}, the number $c_\ell$ of simple $\ell$-cycles ($\ell \ge 3$) satisfies $2\ell\, c_\ell \le (2M)^{\ell/2}$. A specified $\ell$-cycle is monochromatic with probability $m\binom{s_0}{\ell}/\binom{n}{\ell}$ (zero for $\ell > s_0$); in either case this is at most $m^{1-\ell}$ factor by factor. Setting $x = \sqrt{2M}/m = \sqrt{2\beta}\,m^{-1/3} \le 1/2$ and applying a union bound gives
\[
  \Prb[\text{monochromatic cycle}]
  \le \sum_{\ell=3}^{n} c_\ell m\frac{\binom{s_0}{\ell}}{\binom{n}{\ell}}
  \le \frac{mx^3}{6(1-x)} \le \frac{2^{3/2}}{3}\beta^{3/2} \le \beta^{3/2}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onesided-quartet}]
Randomly relabel $Q_{\mathrm{TC}}(m, 3r)$; every outcome is $\varepsilon$-far. Fix coins for which the one-sided tester accepts all consistent tables simultaneously. If $q \le m^{4/3}/96$, then $M \le 6q \le m^{4/3}/16$, so Lemma~\ref{lem:trace-cycle} bounds rejection probability by $(1/16)^{3/2} = 1/64$. Averaging over coins contradicts soundness.
\end{proof}

\begin{corollary}[Arbitrary sizes $n \ge 60m$]\label{cor:onesided-arbitrary}
Theorem~\ref{thm:onesided-quartet} holds without divisibility assumptions for every integer $n \ge 60m$.
\end{corollary}

\begin{proof}
Set $r = \lfloor n/(3m)\rfloor \ge 20$ and $n' = 3mr \ge (19/20)n$. In a uniform random ordering, place $Q_{\mathrm{TC}}(m, 3r)$ on the first $n'$ labels and append $n - n'$ successive singleton blocks at the end (using the same quartet rule with fallback order respecting block order). Restricting any binary tree to the first $n'$ labels preserves all previously counted errors, so dividing by $\binom{n}{4} \le n^4/24$ gives
\[
  d \ge \left(\frac{n'}{n}\right)^4 \frac{4}{9m}\left(1 - \frac{1}{m}\right)\left(1 - \frac{2}{m}\right)
  \ge \left(\frac{19}{20}\right)^4 \frac{20}{81m} > \frac{1}{5m} \ge \varepsilon.
\]
Singleton blocks contain no cycles, and any fixed $\ell$-cycle lies inside a nonsingleton block with probability $m\binom{3r}{\ell}/\binom{n}{\ell} \le m^{1-\ell}$. Thus Lemma~\ref{lem:trace-cycle} extends verbatim.
\end{proof}

\section{Verification Scope, Reproducibility, and AI Contributions}\label{sec:verification}

\subsection{Verification Scope and Reproduction}

The companion repository ships the standalone standard-library Python script \texttt{verifiers/verify\_quartet\_nonadaptive.py} (Python~3.10+, zero external dependencies) at
\begin{center}
\url{https://github.com/Aargau/quartet-nonadaptive-testing}.
\end{center}
From the repository root, execute:
\begin{verbatim}
python -I -B verifiers/verify_quartet_nonadaptive.py --selftest
\end{verbatim}
Running with \texttt{-O} aborts immediately with a nonzero exit code so assertions cannot be silently disabled.

We explicitly separate what the finite script checks from what rests on the mathematical proofs:
\begin{itemize}
\item \emph{Exhaustive finite domains and exact identities:} all $81$ four-leaf rooted tables ($15$ trees, $66$ bad tables with invalid-pivot histogram $36/24/6$, and all $48$ forced triple rules; Lemma~\ref{lem:bad4}); all $27$ comparison triple patterns for the two-edge cherry functional (Proposition~\ref{prop:cherry}); all $59{,}049$ five-label pivot-charge tables and strict-majority balance tests ($n \in \{9, 10, 17, 25, 33\}$); exact rational constants of Lemma~\ref{lem:rooted-sqrt}, Link~3, and Link~4; exact hypergeometric variance bound~\eqref{eq:hypergeom-var} including complete multi-set families ($D \in \{5,\dots,9\}$, max observed $\Var/\text{bound} > 0.5$) and capped/interior sample lifts; exact integer query budgets for Theorem~\ref{thm:preorder}, Theorem~\ref{thm:quartet-upper}, and the alternative schedule up to $1/\alpha = 2^{79} + 1$; exact balanced-partition cycle probabilities and trace bounds; exact conditional fairness laws ($32$ distinct laws across $552$ eligible labelings), fourth replica moments with two moving knots, nine exact star TVs, and Theorem~\ref{thm:twosided} farness and TV ceiling ($0.176899 < 0.326$).
\item \emph{Instance-level recursion and anchor tests:} Link~1 accounting on $n = 6$ ($103{,}950$ cases across $165$ systems) and $n = 7$ non-trivial interior cases ($0 < d_3(r) \le d/8$ with strictly positive right-hand side of~\eqref{eq:link1}); the Section~\ref{sec:preorder} comparison recursion on actual tables ($k \in \{12, 24, 36\}$, checking balanced majority, incidence $\le 6B/u$, layer disjointness,~\eqref{eq:comp-charge}--\eqref{eq:comp-layer}, and exact $\Var/\mu \le 37$); and the Section~\ref{sec:quartet-upper} rooted recursion using exact subset dynamic programming for $D_w(U)$ (validated against brute force for $n \le 5$, per-node checks at $N \in \{6, 8, 10\}$, and full recursion at $N = 12$ verifying constructed-tree errors $\le$ total charge).
\item \emph{Mutation self-test (\texttt{-{}-selftest}):} six injected falsehood mutants (a corrupted four-leaf invalid-pivot claim, a perturbed cherry functional weight, a corrupted resolved quintet, a hypergeometric variance bound missing the quadratic term, a tightened pivot threshold, and a dropped $\mathcal{D}_*$ heavy-light clause) are verified to fail with \texttt{AssertionError}.
\item \emph{Scope boundary:} finite checks, seeded reachability simulations, and $n = 13$ quartet-trial sanity checks supplement the proofs but do not machine-certify the asymptotic theorems; no formal proof-assistant mechanization (e.g., Lean~4) is claimed.
\end{itemize}

\subsection{AI Contributions and Audit Record}

This work was directed and authored by Justin Bronder (ORCID: \texttt{0009-0006-0452-8314}) using an AI-assisted multi-model workflow with blind cross-model adversarial auditing. Initial drafts of the uniform quintet stability proof, the log-free two-sided offset-averaged Hellinger lower bound, and the log-free weighted-layer upper bounds were developed with GPT-6.3 (Astra), while initial formulations of the one-sided random-block lower bound and multi-scale quartet reduction were developed with Gemini. Independent blind adversarial audits of the baseline package, the two-sided lower bound, and the final log-free upper bounds, citations, and verifier suite were performed by Claude Mythos~5.2, whose independent test suite and coverage findings were incorporated into the final manuscript and companion verifier. All mathematical claims, derivations, citations, and executable checks were reviewed and verified by the author.


\begin{thebibliography}{9}

\bibitem{BKW2025}
Y.~Bao, S.~Kannan, and E.~Waingarten,
\emph{Nearly Tight Bounds on Testing of Metric Properties},
Proceedings of the 2025 Annual ACM--SIAM Symposium on Discrete Algorithms (SODA~2025), pp.~403--445; arXiv:2411.08989.

\bibitem{CLR2011}
M.-S.~Chang, C.-C.~Lin, and P.~Rossmanith,
\emph{New fixed-parameter algorithms for the minimum quartet inconsistency problem},
Theory of Computing Systems \textbf{47} (2010), no.~2, 342--367, doi:10.1007/s00224-010-9276-5.

\bibitem{FGSY2017}
J.~Fox, L.~Gishboliner, A.~Shapira, and R.~Yuster,
\emph{The removal lemma for tournaments},
Journal of Combinatorial Theory, Series~B \textbf{136} (2019), 110--134; arXiv:1710.05317.

\bibitem{FoxSudakov2008}
J.~Fox and B.~Sudakov,
\emph{Unavoidable patterns},
Journal of Combinatorial Theory, Series~A \textbf{115} (2008), no.~8, 1561--1569; arXiv:0803.2375.

\bibitem{GoldreichRon2011}
O.~Goldreich and D.~Ron,
\emph{Algorithmic aspects of property testing in the dense graphs model},
SIAM Journal on Computing \textbf{40} (2011), no.~2, 376--445, doi:10.1137/090749621.

\bibitem{KolbePandey2026}
B.~Kolbe and S.~Pandey,
\emph{Testing Hyperbolic Metrics Optimally},
arXiv:2612.35889v1 (December 21, 2026).

\bibitem{Lin2026}
C.-C.~Lin,
\emph{Strong Testability of Full Quartet Consistency with Polynomial Query Bounds},
arXiv:2608.00987v2 (November 23, 2026).

\bibitem{Mnich2011}
M.~Mnich,
\emph{Kernelization of Graph Problems},
Ph.D.\ thesis, Technische Universiteit Eindhoven, 2011.

\end{thebibliography}
\end{document}